\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Sharp comparison costs for noisy multiselection}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Sharp comparison costs for noisy multiselection\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
A comparison of two distinct items is independently reversed
with probability $p<1/2$. We determine the leading expected cost
of finding $r$ equally spaced ranks up to rank $k$ among $n$
items, with worst-case error $\delta\to0$. For $k\le n/2$ or
$r\ge2$ the answer is
$n\log(k/\delta)/D+k\log r/C$ to relative error $o(1)$,
where $D$ is the divergence between opposite comparisons and
$C$ the information capacity of a comparison. The same cost
suffices to return every induced rank class. The result includes
single selection, unordered and ordered retrieval, and sorting
at small error. A conditional independence argument forces
local comparisons even when the output consists of a single
label. A separate entropy argument charges comparisons crossing
rank blocks without charging the local ones again.
\end{abstract}

\section{Statement}

There is an unknown strict total order on $n$ labeled items,
with rank one best. A query compares two items. The answer is
reversed with a fixed probability $p\in(0,1/2)$ independently
at each query, including repetitions. Algorithms may randomize
and stop adaptively. We minimize the worst-case expected number
of queries subject to probability of any output error at most
$\delta$ on every order. Set
\[
  C=\log2+p\log p+(1-p)\log(1-p),\qquad
  D=(1-2p)\log((1-p)/p).
\]
All logs are natural. For $1\le r\le k\le n$ put
$Q=\{\lceil jk/r\rceil:1\le j\le r\}$.
The basic output is the label at each requested rank. The
partition output also assigns every remaining label to the
correct open interval between successive requests or outside
their range.

\begin{theorem}\label{main}
Along every sequence $n\to\infty$, $\delta\to0$, for either
output, the optimal expected cost is
\begin{equation}\label{mainformula}
 (1+o(1))\left(\frac{n\log(k/\delta)}{D}
                         +\frac{k\log r}{C}\right)
\end{equation}
if $k\le n/2$ or $r\ge2$. For $r=1$ the formula holds for all
$k$ with $k$ in the first term replaced by $\min(k,n+1-k)$.
\end{theorem}

For example, finding just the median costs
$(1+o(1))n\log(n/\delta)/D$. For $k\le n/2$ the same leading
cost $n\log(k/\delta)/D$ applies to finding the $k$th item or
returning the unordered best $k$. Indeed the partition output
suffices for the latter task, and the proof below gives its
lower bound separately. The sorted best $k$ cost an additional
$k\log k/C$ at the precision of \eqref{mainformula}. This
precision is relative to the sum. A smaller summand need not
be identifiable when it is of lower order.

\paragraph{Related work.}
Feige et al.\ \cite{FRPU} developed the classical noisy
comparison model. See also \cite{Zhu} for noisy function
computation and \cite{BMW} for selection and partition in
restricted rounds. Braverman, Mao and Peres \cite{BMP} study
sorted top-$k$ with a round budget. Gu, Li and Xu \cite{GLX}
obtain the same leading expression as our single selection bound
for a threshold of noisy bits. Their queries read individual
bits, while here the truth of a comparison depends on two ranks.
Gu and Xu \cite{GX} obtained the sharp
sorting constant for vanishing error with a suitable choice
of error sequence, and sharp expected bounds for noisy binary
search. Our proof uses their idea of separating within-block
comparisons from the information required to identify the blocks,
and their sampled-pivot approach. With few requested labels,
the output itself can have far too little entropy. Our argument
uses the conditional rank of a reported label under a uniform
interleaving to recover the missing block information.

\section{Local evidence for a requested rank}

Use a uniform random order for lower bounds and expose the
algorithm's independent seed as part of the transcript. We can
generate the order by first assigning the labels uniformly to
consecutive blocks of prescribed sizes, and then giving the labels
in each block independent uniform coordinates in $[0,1]$,
smaller first. Conditional on the assignments, cross-block
answers do not depend on these coordinates.

\begin{lemma}\label{local}
Consider a partition into consecutive blocks of sizes $N_b$
with $\min_b N_b\to\infty$. In each block request a label at
local rank $a_b$ and write $v_b=\min(a_b,N_b+1-a_b)$.
Suppose $L\to\infty$, $\delta\to0$, and for every block
\begin{equation}\label{mass}
 \log(n/\delta)+\log(v_b/N_b)\ \ge\ L-o(L)
\end{equation}
uniformly. If the expected total query count is $O(nL)$,
the expected number of queries within blocks is at least
$(1-o(1))nL/D$.
\end{lemma}

We need the following elementary posterior fact.

\begin{lemma}\label{atom}
If independent Bernoulli variables have probabilities $p_i$,
the probability that their sum equals any specified integer
is at most
\[
  1-c_0\min\left(1,\sum_i\min(p_i,1-p_i)\right)
\]
for a numerical $c_0>0$.
\end{lemma}
\begin{proof}
Represent each variable as its more likely outcome unless an
independent flag of probability $2\min(p_i,1-p_i)$ turns it into
a fair coin. If any flag is on, the maximum atom is at most
$1/2$. Bound the probability of no flags by an exponential.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{local} for rank labels]
We work with the actually sampled coordinates as well as the
transcript. This joint law will be conditioned in two different
ways. Fix $0<\alpha<1/4$. For each block take its reported pivot
and let $z_b$ be its coordinate. If a reported label does not
belong to its block, choose a fixed label of the block instead,
using the true block assignments. The resulting success
probability is still at least $1-\delta$.

Put $w_b=v_b/(N_b L)$, and consider the strips
$[z_b-w_b,z_b]$ and $[z_b,z_b+w_b]$. Use only blocks in which
both strips fit. Call a nonpivot outside their union an exterior
label. The expected number of labels outside the exterior of usable
blocks is $o(n)$. To see this, on success use the true order statistic
as pivot. The chance of either endpoint obstruction is at most
$2/L$ by Markov's inequality for the count in an endpoint strip.
The expected maximal fraction in any interval of length $2/L$
is $o(1)$ uniformly for $N_b\ge\min_b N_b\to\infty$.
For example use a fixed fine mesh, convergence of its empirical
counts, then refine the mesh. The number of pivots is $o(n)$.
On failure bound the lost fraction by one.

For an exterior label $i$, consider moving only its coordinate
to a uniform point $v$ in the strip across the pivot. Count in
$d_i$ every comparison of $i$ to a label of the same block whose
coordinate lies between its original coordinate and the far
endpoint of that strip. Only such answers can change their law.
Importantly,
\begin{equation}\label{disjoint}
         \sum_{i\text{ exterior}} d_i\le Q_{\rm in},
\end{equation}
where $Q_{\rm in}$ counts all internal comparisons. For two
exterior labels on the same side only the one farther from the
pivot can charge the pair. For labels on opposite exteriors
neither can. This is the reason for leaving the two strips out
of the charged population.

Let $R_i(v)$ be the likelihood of the observed transcript at the
original coordinates divided by that at the changed coordinates.
On the joint law, except for $o(n)$ labels in expectation, exterior
labels satisfy
\begin{equation}\label{good}
       \frac1{w_b}\int_{\text{opposite strip}}
                  \log R_i(v)\,dv\le Dd_i+\alpha L .
\end{equation}
Here is the detail needed for adaptive queries. For this estimate
alone, define the strips using the \emph{true} pivot before
sampling any noise. Fix all true coordinates, assignments and
random seed. Each log likelihood increment averaged over $v$
is the fraction of this strip that reverses the order of the
queried pair times a signed $\log((1-p)/p)$, with positive
sign for a truthful answer. Its conditional mean is the same
fraction times $D$. The fraction is predictable. After centering,
the sum for $i$ is a stopped martingale of second moment bounded
by a constant times the expected number of comparisons involving
$i$, by truncation and the martingale isometry. Summing over
labels and applying Chebyshev gives $O(n/(\alpha^2 L))$ exceptions
in expectation. Switching to the reported pivots adds at most
$n\delta$ expected exceptions. Query choices and stopping introduce
no extra likelihood factors in a fixed transcript.

Suppose along a subsequence $\E Q_{\rm in}\le(1-4\alpha)nL/D$.
Call a label weak if it is exterior in a usable block, satisfies
\eqref{good}, has $d_i\le(1-2\alpha)L/D$ and has total query
degree at most $L^2$, counting repetitions. By \eqref{disjoint},
Markov's inequality and the total cost assumption, the expected
number of weak labels is at least $c_\alpha n$ for large $n$,
where $c_\alpha>0$.

Now fix the transcript and block assignments. Among nonpivots of
degree at most $L^2$, color the comparison graph greedily using
at most $\lfloor L^2\rfloor+1$ colors. Subdivide the classes to
size at most $s=\lceil n/L^2\rceil$. There are at most
$2\lceil L^2\rceil+2$ classes. Select a largest class in
\emph{conditional expected weak count}, using only these fixed
data. When $L^2>n$ use at most $n$ singleton classes. In either
case the selected class has expected weak count at least
$c'_\alpha s$ unconditionally, with an empty class allowed if
no label is eligible. Indeed the number of classes is $O(n/s)$.

Condition also on every coordinate outside that class. The
remaining coordinates are conditionally independent. The
transcript likelihood is a product over queries, no factor
involving two remaining labels. Pivots, strip endpoints and
all comparison partners are fixed. For each remaining $i$ write
$p_i$ for the conditional probability of being below its pivot
in coordinate and $b_i$ for its conditional probability of being
weak. The following comparison is pointwise in the conditioning:
\begin{equation}\label{switch}
 \min(p_i,1-p_i)\ge
       \tfrac12 w_b e^{-(1-\alpha)L}\, b_i .
\end{equation}
Indeed, for each possible weak coordinate $x$ on one side,
\eqref{good} and Jensen's inequality give an integral of posterior
density on the opposite strip at least
$w_b e^{-(1-\alpha)L}$ times the density at $x$. Integrate
over such $x$, a set of length at most one. The original side
already has at least its weak mass. Use the side carrying at
least half the weak mass to obtain \eqref{switch}.

Success prescribes the total number of class members before
their respective pivots, by summing the required within-block
counts after subtracting known contributions. By Lemma~\ref{atom}
and \eqref{switch}, the conditional error is at least
\[
 c_0\min\left(1,\tfrac12\min_b w_b\,
                        e^{-(1-\alpha)L}\sum_i b_i\right).
\]
Since $0\le\sum_i b_i\le s$ and its expectation is at least
$c'_\alpha s$, concavity of the truncated linear function
(or its chord from zero to $s$) gives
\[
 \delta\ \ge\ c''_\alpha
        \min\big(1,\,s\min_b w_b\,e^{-(1-\alpha)L}\big).
\]
The second entry divided by $\delta$ is at least
$\exp(\alpha L-o(L))/L^3$ by \eqref{mass} and $s\ge n/L^2$.
This contradicts $\delta\to0$ and proves the bound.
\end{proof}

\subsection{The unordered set alone}

Suppose only the unordered first $k$ are needed, $k\le n/2$.
Put $L=\log(k/\delta)$ and $w=\max(1,\lfloor k/L\rfloor)$.
Omit the $2w$ ranks from $k-w+1$ to $k+w$.
For a fixed remaining rank $j>k+w$ move the item there to
rank $s\in\{k-w+1,\ldots,k\}$ by insertion, preserving all
other relative orders. Denote the original order by $\sigma$
and the alternative by $\sigma'$. For each $j,s$ this is a
bijection of orders. Write $e(\sigma,j,s)$ for the probability
under $\sigma'$ of reporting the original first-$k$ set.
For fixed $\sigma'$ and $j$, the $w$ original answers are its
first $k+1$ labels with rank $s$ deleted. They are distinct
incorrect answers. Thus averaging uniformly in $\sigma,s$
gives $\E e\le\delta/w$. For $j\le k-w$ insert instead at
$s\in\{k+1,\ldots,k+w\}$. Now the original answers consist
of the first $k-1$ labels of $\sigma'$ and its label at $s$.
The same bound holds.

For each pair of orders the transcript divergence from the
original to the alternative equals $D$ times the expected number
of comparisons whose true outcome changes. This follows by the
likelihood chain rule, since the increments are bounded and
the expected stopping time is finite. Projecting onto the event
of returning the original set bounds the divergence below by
$(1-\delta)\log(1/e)-\log2$. Average in $\sigma,s$ and use
Jensen. For each $j$ the resulting bound is at least
$(1-\delta)\log(w/\delta)-\log2$. Every changed comparison
involves rank $j$ and a rank in the traversed interval. The
maximal such charge sets over $s$ are disjoint across $j$,
just as in \eqref{disjoint}. Summation gives the desired bound
since $2w=o(n)$ and $\log(w/\delta)\ge L-O(\log L)$.

\section{Information outside the blocks}

\begin{lemma}\label{external}
For $M=o(n)$ prescribed consecutive blocks of sizes $N_b$
each containing a requested rank, assume $\E Q=O(n\log n)$,
where $Q$ is the total number of comparisons. The expected
number of cross-block comparisons satisfies
\[
 C\,\E Q_{\rm out}\ \ge\
       \log\frac{n!}{\prod_b N_b!}-o(n\log n).
\]
\end{lemma}
\begin{proof}
Let $A$ be the uniform assignment of labels to blocks. Augment
each comparison by a flag indicating that both labels belong
to the same block. Connect the endpoints of each flagged pair.
We first show that the augmented transcript, including the seed,
leaves $o(n\log n)$ entropy in $A$.

Condition on $A$, the seed and that transcript. Inside any block
condition further on the relative orders within each connected
component. All ways of interleaving these component orders remain
uniform, since each gives the same likelihood for every answer.
If a requested label is returned in a component of size $s$ in
a block of size $N_b$, its chance of being at the requested rank
is at most $s/N_b$. Indeed the component must occupy that position.
Take $s=0$ for an answer outside its block. Thus $\E(N_b-s)\le
N_b\delta$ for each block. The number of components there is at
most $1+N_b-s$. Without conditioning on $A$, the graph is known
from the augmented transcript. Its component identities need only
one block index per component, giving conditional entropy at most
$(M+n\delta)\log M=o(n\log n)$.

To bound information gained, generate the internal orders by
independent continuous priorities attached to the labels,
independent of $A$ and the seed. Reveal these priorities for
free in the information upper bound. An internal answer now has
zero conditional information once the flag is given. A cross-block
answer passes through a binary symmetric channel, giving at most
$C$ nats. The flags themselves have low cost. Given the past,
a flag is certain for endpoints already connected. On all other
queries a positive flag merges two components, so there are at
most $n$ such positives in total. Pad the transcript after stopping
with deterministic symbols. The next query and whether to stop
are determined by past answers and seed. By concavity of binary
entropy $h$, the sum of conditional flag entropies is at most
\[
          \E Q\cdot h\big(\E R/\E Q\big),
\]
where $R$ counts merges. Indeed use the merge bit instead of the
flag and apply Jensen with weights given by the probabilities of
active histories. This is $O(n\log\log n)$ using $\E R\le n$
and $h(x)\le x\log(e/x)$. The chain rule, first on finite prefixes
and then by passage to the limit, proves the lemma.
\end{proof}

\subsection{Combining the charges}

It suffices to argue along subsequences with limiting $k/n$ and
$\log(1/\delta)/\log n$ in the extended reals, and with total
expected cost at most a constant times the proposed answer.
Reflect the order if necessary for a single request.
If $k=o(n)$, use Lemma~\ref{local} on one block with rank $k$,
$L=\log(k/\delta)$. The term $k\log r$ is $o(nL)$.
For $k$ bounded below by a positive fraction of $n$ put
$L=\log(n/\delta)$, changing the first term by $O(n)$.
There is a request of depth $\Omega(n)$, using $j=\lfloor r/2
\rfloor$ if $r\ge2$. The one-block proof suffices when
$L/\log n\to\infty$ or $r<(\log n)^8$.

In the remaining case let $l=\log n$, $H=\lceil n/l\rceil$.
Split $[1,k-H]$ into $\lfloor r/l^4\rfloor$ consecutive blocks
of lengths equal up to rounding. These lengths are
$\Theta((k/r)l^4)$, so each block has a requested rank within
$\lceil k/r\rceil$ of its midpoint. Make the rest one block.
It contains a requested rank within $\lceil k/r\rceil$ of
$k-H/2$, of local depth at least $H/3$. Thus \eqref{mass} holds
and all block sizes diverge. The log multinomial coefficient is
at least
\[
 (k-H)(\log r-4\log l-O(1))-O(n)=k\log r-o(n\log n)
\]
by bounding each block factorial by its size to its size and
using $\log(n!)\ge n\log n-n$. Adding Lemmas~\ref{local}
and \ref{external} proves the lower bound. This argument uses
only the requested labels.

\section{Upper bound}

We give algorithms in both limiting regimes. This suffices for
an assertion about the infimum, since any putative violating
subsequence has a further subsequence with $k/n$ converging.
All constants in cost bounds may depend on the fixed $p$.

\subsection{Primitives}

A sequential comparison with error at most $\gamma$ stops when
the signed log likelihood ratio exits
$(-\log(1/\gamma),\log(1/\gamma))$. Under either truth its
expected cost is at most
\[
          \frac{\log(1/\gamma)+\log((1-p)/p)}{D}.
\]
This follows from the likelihood ratio bound for errors and
the drift $D$ toward the correct boundary, with overshoot of
at most one step. The drift estimate can first be applied at
a bounded truncation and then passed to the limit.

On a sorted list of length $s$ we use two noisy searches for
the insertion gap. For preliminary routing, Theorem~10 and
Remark~11 of \cite{GX} give error $\gamma$ and expected cost
\begin{equation}\label{route}
       (1+o(1))\log s/C+O_p(\log(1/\gamma))
\end{equation}
as $s\to\infty$, in natural log units. Here $O_p$ denotes
dependence of a deterministic constant on $p$. For reliable
operations use a bound of $O_p(\log(s+1)+\log(1/\gamma))$
with a deterministic cap. For clarity, form a balanced binary
tree of intervals of gaps with a downward chain at every leaf.
At a node check the interval bounds and choose the proper child
if inside, moving to the parent if outside. At a chain node
check the leaf bounds and continue down if inside. Use constant
size independent majorities so the entire step is correct with
conditional probability at least $9/10$. Each correct step adds
one to depth of the last common ancestor with the target ray
minus distance from that ancestor, and a wrong step loses at
most one. A binomial tail bound makes this progress exceed tree
height within the stated cap except with probability $\gamma$.
Return the corresponding gap, using an arbitrary default on
an unfinished search. The cap applies even to malformed input.
Repeated insertion thus sorts $s$ items with error at most
$\gamma$ in $O_p(s\log((s+1)/\gamma))$ comparisons.

\subsection{A small prefix}

Suppose $k=o(n)$ and let $L=\log(k/\delta)$. First note a
fallback procedure on $s\ge k$ items costing $O_p(sL)$ and
returning the sorted best $k$ with error at most $\delta/4$.
Make groups of size at most $k$, full except possibly the last,
and combine by a balanced binary tree padded with empty groups.
At every merge keep the best $k$ of at most $2k$ labels, or all
if fewer. Deterministic linear-time selection and partition use
at most $B k$ noiseless comparisons for a constant $B$.
For example, grouping by fives and selecting the median of
the group medians gives recursive sizes at most $\lceil s'/5
\rceil$ and $7s'/10+O(1)$ on an input of size $s'$.
At height $h\ge1$ above the leaves use independent majorities
with error $\delta/(16 B k^2 2^h)$ per comparison, capping
the number of simulated comparisons even on inconsistent data.
Only the at most $k$ nodes per height containing true best-$k$
labels among their original leaves need to be correct. Their
failure probabilities sum to at most $\delta/16$. The cost
is $O_p(s\sum_{h\ge1}2^{-h}(L+h))$. Finish by reliable sorting
of the final $k$ with error at most $\delta/16$.

Now sample uniformly without replacement
\[
        a=\left\lceil k\min\{\sqrt{n/k},L\}\right\rceil
\]
items. Eventually $k<a=o(n)$. Sort these with error at most
$\delta/10$, costing $o(nL)$ since $\log(a/\delta)=O(L)$.
Use their $(k+1)$st item as pivot. Keep all sampled items.
For each remaining item use one sequential comparison with
error $\delta/(10k)$ to decide whether it beats the pivot.
Keep the putative winners. Provided the sample order was correct,
no best-$k$ label is lost except with probability at most
$\delta/10$ by a union bound. The expected number kept is at
most
\[
        a+(k+1)(n+1)/(a+1)+n\delta/10+n\delta/(10k)=o(n),
\]
using the unconditional mean of the true sample order statistic
and charging all items on a sample error. Apply the fallback to
the survivors. Everything discarded belongs after rank $k$ on
success. The sequential comparisons cost at most $n(L+O_p(1))/D$
in expectation and all other costs are $o(nL)$.

\subsection{A macroscopic prefix}

Assume $k/n$ is bounded away from zero. Write $l=\log n$,
$L=\log(n/\delta)$ and
\[
       m=\min\{\lceil n/l^6\rceil,\lceil r l^6\rceil\},
       \quad a=\min\{m,\lceil (k/n+1/l)m\rceil\},
       \quad b=\lceil l^{10}\rceil .
\]
Use error $\gamma_*=\delta/(100n^5)$ per reliable insertion
or repair. There will be fewer than $10n^2$ such operations,
including fallbacks. Each has deterministic cost $O_p(L)$.
Use fresh randomness and noise in all calls.

\paragraph{Pivots and preliminary routing.}
Reliably sort a uniform sample of $m$ pivots, at cost $o(nL)$.
Use the first $a$ of these to define $a+1$ open cells, with
sentinels at the ends. Treat all other labels, including unused
sample items, as ordinary items. If $a<m$, first compare each
ordinary item with pivot $a$ by a majority with error at most
$l^{-25}$. Put predicted losers in the tail cell and route the
rest by \eqref{route} on the $a$ pivots, with error $l^{-25}$
and cap $\lceil l^{30}\rceil$ (default to an arbitrary cell).
If $a=m$, route every ordinary item directly by \eqref{route}.
On a correct pilot sort the cap adds error $O_p(l^{-29})$
by Markov. The expected number wrongly routed, counting every
item on pilot failure, is $O_p(n l^{-25})$.

The $a$th true sample rank has mean $a(n+1)/(m+1)$.
For $a<m$ this and the majority error bound give at most
$k+o(n)$ expected full routes, counting pilot failure separately.
If $a=m$ then $k=n-o(n)$. The capped cost on pilot failure
contributes at most $n\lceil l^{30}\rceil m\gamma_*=o(n)$
in expectation. Since $\log a\le\log r+O(\log l)$,
the expected preliminary cost, including majorities, is at most
\begin{equation}\label{pre}
                    k\log r/C+o(nL).
\end{equation}

\paragraph{Certification.}
In each cell divide its provisional items arbitrarily into
groups of size $b$ with one possible smaller group. Sort each
group by mergesort with majorities, giving failure probability
at most $l^{-5}$ per group at total cost $O_p(n(\log l)^2)$.
Verify each proposed chain, including the two bounding pivots
when present, by sequential comparisons of consecutive entries
with error $\delta/(100n)$ per edge. A rejected chain sends
all its items to repair. There are at most $n/b+a+1=o(n)$
groups and at most $n+o(n)$ edges. Thus verification costs at
most $(1+o(1))nL/D$ in expectation. With probability at least
$1-\delta/40$ all its answers are truthful for large $n$.
On that event and correct pilot sorting, all retained chains
are in their correct cells and in true order.

The expected number of items sent to repair is $o(n)$. Charge
at most $b$ per wrong route, at most $nl^{-5}$ in expectation
for bad group sorts, and at most $b$ per false rejection of
a correct edge. Use reliable insertion search on the pivot list
to assign every repair item to its true cell at expected total
cost $o(nL)$. Cell sizes now give all pivot ranks.

\paragraph{Finishing the answer.}
If $a<m$ and the computed rank of pivot $a$ is below $k$
numerically, sort the entire input reliably. The probability
of this fallback is $o(1)$. Indeed the number of sample labels
among the best $k$ has mean $km/n$ and variance at most $m$,
so the chance of at least $a$ is at most $l^2/m=o(1)$.
The total failure probability of the high-confidence operations
is also $o(1)$. Otherwise we need only cells containing requested
ranks. If $a<m$ these exclude the tail. If $a=m$ they may
include it.

With probability $1-o(1)$ every gap of the original full sample,
including its ends, contains at most $G=\lceil 4n l/m\rceil$
items. Indeed a specified interval of $G$ ranks misses the
sample with probability at most $e^{-mG/n}$. Take a union bound
over starting positions. This gap bound applies to all needed
cells on correct classification without fallback.
If $m=\lceil r l^6\rceil$, there are at most $rG=o(n)$ items
in needed cells on that event. Reliably sort those cells.

In the other case $G=O(l^7)=o(b)$. In any needed cell with
at most one retained chain, reliably insert the repaired items
into that chain or an empty list. A needed cell with multiple
retained chains must have received more than $b$ provisional
items, hence at least $b-G$ wrong routes on the good event.
Reliably sort these cells from scratch. Their total true size
is at most $G/(b-G)$ times the number of wrong routes, hence
$o(n)$. Exceptional events of probability $o(1)$ cost at most
$O_p(nL)$ in this finishing stage. The expected finishing cost
is therefore $o(nL)$. Both branches give the full partition
because a cell without a request lies within one output interval.

A union bound on verification errors and all reliable operations
gives error below $\delta$. Preliminary errors were charged to
work, without any requirement that they all be absent. Combining
the verification cost with \eqref{pre} proves Theorem~\ref{main}.

\section{Scope}

The formula concerns expected queries under a worst-case input
and vanishing error. It uses independent repeatable comparisons.
A persistent error on each pair would invalidate the verification
step. The grid allows an additive entropy charge because many
disjoint blocks contain a sufficiently deep requested rank. The
argument here does not give a sharp formula for arbitrary
irregular rank sets.

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}